\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Local discrimination across the Su--Schrieffer--Heeger transition},
  pdfauthor={Lin Tao},
  hidelinks,
  pdfcreator={LaTeX}}

\title{Local discrimination across the Su--Schrieffer--Heeger
transition}
\author{Lin Tao\\[2pt]
  \small Independent Researcher, Shanghai, China\\
  \small \texttt{teller.lin@outlook.com}\\
  \small ORCID: 0009-0004-1291-515X}
\date{December 19, 2026}

\begin{document}
\maketitle
\begin{abstract}
We compare opposite dimerizations of the infinite half-filled
Su--Schrieffer--Heeger chain using the reduced states of the same interval.
Let \(x=\varepsilon L\), where \(L\) is the number of cells. The optimal
single-copy trace distance is uniformly of order \(x\log(1/x)\).
One normalized interval-mode occupation realizes this order with an
explicit coefficient. We also prove a root-fidelity deficit uniformly of
the square of that order. For any fixed target error below one half,
the optimal number of independent interval records is therefore of order
\([x\log(1/x)]^{-2}\), even for arbitrary joint even measurements.
The converse uses a finite Slater purification and an inverse-power
estimate for critical interval waves, without assuming a gap in the
reduced occupation spectrum.
\end{abstract}

\section{Model and statement}\label{model-and-statement}

Take the infinite Su--Schrieffer--Heeger chain with two sites \(A,B\) in
each cell and no physical boundary. In model \(s=\pm1\), the two
positive hopping amplitudes are \(J(1+s\varepsilon)\) within a cell and
\(J(1-s\varepsilon)\) from \(B_n\) to \(A_{n+1}\), where \(J>0\) and
\(0<\varepsilon<1\). The cell convention and site phases are common to
both models. At zero temperature and half filling the negative-energy
band is occupied. Let \(\rho_s\) be the reduced state of the complete
cells \(0,\ldots,L-1\). Write \[
D=\tfrac12\|\rho_+-\rho_-\|_1,\qquad x=\varepsilon L,\qquad a(x)=\tfrac{2}{\pi}x\log(1/x).
\] Both reduced states commute with the interval particle number. The
Helstrom projector is therefore an admissible local even measurement.
Its equal-prior success probability is \((1+D)/2\).

\textbf{Theorem.} Uniformly for all integers \(L\ge1\) and
\(0<x\le1/4\), there is a local one-mode occupation measurement with
total variation \(D_{\rm mode}=a(x)+O(x)\). The optimal distance
satisfies \(D_{\rm mode}\le D\le 2a(x)+O(x)\). The multiplicative
constant in the \emph{optimal} leading term is not determined.

For the root fidelity \(F=\|\sqrt{\rho_+}\sqrt{\rho_-}\|_1\), there are
\(c,C,x_0>0\) such that \(c\,a(x)^2\leq1-F\leq C\,a(x)^2\), uniformly
for all \(L\ge1\) and \(0<x<x_0\). For \(n\) independent local records
the hypotheses are \(\rho_+^{\otimes n},\rho_-^{\otimes n}\). At either
fixed equal-prior mean error or fixed maximum conditional error
\(\eta\in(0,1/2)\), the optimal copy count is
\(\Theta_\eta(a(x)^{-2})\) among joint even POVMs. No optimal
leading constant is claimed for the fidelity or copy count.

\section{Occupation of a normalized interval
mode}\label{occupation-of-a-normalized-interval-mode}

Write \(k=\pi+q\), with \(-\pi<q\le\pi\). The off-diagonal entry of the
Bloch Hamiltonian is \(2Je^{-iq/2}(i\sin(q/2)+s\varepsilon\cos(q/2))\);
the diagonal vanishes. With
\(r(q)=(\sin^2(q/2)+\varepsilon^2\cos^2(q/2))^{1/2}\) and
\(b(q)=\varepsilon\cos(q/2)/r(q)\), the two occupied-band projectors
differ by \[
P_+(q)-P_-(q)=-b(q)
\begin{pmatrix}0&e^{-iq/2}\\e^{iq/2}&0\end{pmatrix}.
\] Here \(b(q)\ge0\) and the singular values are both \(b(q)\). Use the
Fourier multiplier notation \(P_s\) for the full one-particle projector.
If \(V\) is the interval zero-extension isometry, then the one-particle
matrix is \(C_s=V^*P_sV\), with
\(C_{ij}=\langle c_j^\dagger c_i\rangle\). Wick determinants are
preserved under restriction, so \(\rho_s=\rho(C_s)\) is a
number-preserving Gaussian state on the finite interval.

Measure \(d^\dagger d\), where
\(d=(2L)^{-1/2}\sum_{n=0}^{L-1}(-1)^n(c_{n,A}+c_{n,B})\). Since
\(\{d,d^\dagger\}=1\), this is an even projection on the interval. The
total variation of the resulting Bernoulli distributions is \[
D_{\rm mode}=\int_{-\pi}^{\pi}F_L(q)b(q)\cos(q/2)\frac{dq}{2\pi},\qquad
F_L(q)=\frac{\sin^2(Lq/2)}{L\sin^2(q/2)}.
\] Put \(u=1/L\). In the low-frequency region \(|q|\le u\), Taylor
remainders yield \(F_L(q)=L[1+O(L^2q^2)]\) and
\(b(q)=2\varepsilon(q^2+4\varepsilon^2)^{-1/2}[1+O(q^2)]\). The errors
in replacing the product, including the cosine, cost at most
\(C L^3\varepsilon\int_0^u q\,dq=O(x)\). In particular, \[
L\int_{-u}^u b(q)\frac{dq}{2\pi}
=\frac{2x}{\pi}\operatorname{arsinh}\!\left(\frac1{2x}\right)+O(x)=a(x)+O(x).
\] In the complement \(F_L\le\pi^2/(Lq^2)\) and
\(b(q)\le\pi\varepsilon/|q|\). The mode's high-frequency contribution is
at most \(C\varepsilon L^{-1}\int_u^\pi q^{-3}\,dq=O(x)\). This proves
the claimed coefficient for the single-mode measurement.

\section{Distances of Gaussian
restrictions}\label{distances-of-gaussian-restrictions}

For finite positive one-particle contractions \(C,B\), Bittel et al.~\cite{bittel} (Supplemental Theorem 8, Eq. (S116)) give the bound \[
D(\rho(C),\rho(B))\le \|C-B\|_1.
\tag{1}
\] To convert their Majorana bound, diagonalize \(C-B\) by a common
number-preserving mode change. A difference eigenvalue \(\lambda\)
contributes two Majorana singular values \(2|\lambda|\); multiplying the
Majorana trace norm by \(1/2\) bounds the state trace norm, which is
itself twice the distance.

We also need an estimate that uses the common large one-particle space.
If \(P,R\) are projections there and \(V\) has a finite-dimensional
domain, then \[
D(\rho(V^*PV),\rho(V^*RV))\le 2\|(P-R)V\|_2,
\tag{2}
\] where \(\|\cdot\|_2\) is the Hilbert--Schmidt norm. Let
\(C=V^*PV,\ B=V^*RV\), and stack the columns
\(W_C=(\sqrt C,\sqrt{I-C})^{\mathsf T}\), and similarly \(W_B\). These
are isometries on two copies of the finite interval one-particle space.
Their Slater vectors, formed by wedging all columns, have the required
reduced correlations when the physical modes are ordered first. If
\(\sigma_j\) are the singular values of \(W_B^*W_C\), their squared
overlap is \(\prod_j\sigma_j^2\). Partial trace and the pure-state
distance therefore give \[
D^2\le1-\prod_j \sigma_j^2
 \le\sum_j(1-\sigma_j^2)
 =\|(I-W_BW_B^*)W_C\|_2^2
 \le\|W_C-W_B\|_2^2.
\] For rectangular \(X,Y\) of common finite-dimensional domain, restrict
the codomain to the span of their images and form the Hermitian
dilations
\(H_X=\left(\begin{smallmatrix}0&X^*\\X&0\end{smallmatrix}\right)\). For
Hermitian matrices \(A,A'\), using their two eigenbases gives
\(\||A|-|A'|\|_2\le\|A-A'\|_2\), since the corresponding entries differ
by replacing \(a-a'\) with \(|a|-|a'|\). The first diagonal block of
\(|H_X|\) is \(\sqrt{X^*X}\). Thus \(\||X|-|Y|\|_2^2\le2\|X-Y\|_2^2\).
Apply this separately to \(PV,RV\) and \((I-P)V,(I-R)V\). The sum gives
(2), without assuming that the local occupations are bounded away from
zero or one.

\section{Uniform optimal upper bound}\label{uniform-optimal-upper-bound}

Define the intermediate fiberwise projection \(R(q)=P_-(q)\) on
\(|q|\le u\) and \(R(q)=P_+(q)\) otherwise. Its compression defines a
valid Gaussian state; this does not split the local interval into
independent momentum factors. The low-frequency difference between
\(P_+\) and \(R\) has compression represented by the integral of
\(v_kv_k^*\otimes\Delta P(q)\), where \(v_k=(e^{ikn})_{n=0}^{L-1}\) and
\(\|v_kv_k^*\|_1=L\). By (1) the distance for this step is at most
\(2L\int_{-u}^ub(q)\,dq/(2\pi)=2a(x)+O(x)\).

For the remaining step, Parseval in all \(2L\) interval modes yields \[
\|(R-P_-)V\|_2^2=L\int_{|q|>u}2b(q)^2\frac{dq}{2\pi}
 \le 2\pi L\varepsilon^2\int_u^\pi q^{-2}dq\le2\pi x^2 .
\] Equation (2) bounds the high-frequency distance by \(O(x)\). Triangle
inequality supplies the uniform upper bound, and an allowed local
occupation measurement supplies the lower bound. This establishes the
full order along every joint path. In contrast, (1) on the whole band
can add an unwanted \(x\log L\), and (2) on the whole band alone gives
only an \(O(\sqrt{x})\) upper bound.

\section{Uniform fidelity and independent-copy
discrimination}\label{uniform-fidelity-and-independent-copy-discrimination}

On two copies of the one-particle interval space use the isometry \[
 W_C=\binom{\sqrt C}{\sqrt{I-C}} .
\] Filling its columns gives a normalized Slater determinant with
physical compression \(C\), hence a purification by Wick's rule in
physical-first mode order. For \(V_1=W_C, V_2=W_D\), the singular values
\(b_i\) of \(V_1^*V_2\) lie in \([0,1]\). The determinant overlap and
Uhlmann's theorem give \[
 1-F(\rho(C),\rho(D))
 \le 1-\prod_i b_i\le\sum_i(1-b_i^2)
 =\|(I-V_1V_1^*)V_2\|_2^2\le\|V_2-V_1\|_2^2. \tag{F1}
\] Here \(\|\cdot\|_2\) is Hilbert--Schmidt. Thus ordinary triangle
inequalities for these fixed isometries suffice. No infinite-volume
overlap enters.

\subsection{Removing the high band}\label{removing-the-high-band}

Put \(q=k-\pi\) modulo \(2\pi\) in \([-\pi,\pi)\) and
\(B=\{|q|\le1/L\}\). Let \(Q_s\) equal \(P_s\) on \(B\) and \(P_0\)
elsewhere, and set \(D_s=V^*Q_sV\). The symbol gives \[
 \|P_s-P_0\|_2\le K\min(1,\varepsilon/|q|),
\] by normalizing the two-component Bloch vector
\((s\varepsilon\cos(q/2),\sin(q/2))\) for \(q\ne0\); its phase factor is shared. Here and below \(K\) denotes a universal bound that may
increase. Consequently \[
 \|(P_s-Q_s)V\|_2^2
 =L\int_{B^c}\|P_s-P_0\|_2^2\frac{dk}{2\pi}
 \le K L\varepsilon^2\int_{1/L}^{\pi}q^{-2}dq\le Kx^2.
\] For rectangular maps \(A,H\) with common finite domain,
\(\||A|-|H|\|_2^2\le2\|A-H\|_2^2\). Indeed dilate each map to a
Hermitian matrix with that map and its adjoint off diagonal, restricting
the range space to the sum of both ranges. Absolute value is 1-Lipschitz
in Hilbert--Schmidt norm for Hermitian matrices by expanding in the two
eigenbases and using \(||u|-|v||\le |u-v|\). Keep the domain block.
Apply this to \(P_sV,Q_sV\) and to their complementary projections times
\(V\). Idempotence now gives \[
 \|W_{C_s}-W_{D_s}\|_2\le Kx. \tag{F2}
\]

\subsection{The critical interval
estimate}\label{the-critical-interval-estimate}

Write \(N=2L\), \(u(p)_r=N^{-1/2}e^{irp}\) for \(0\le r<N\). At
criticality the unfolded chain has dispersion \(2J\cos p\). Thus for
either \(T=C_0\) or \(I-C_0\), \[
 \langle v,Tv\rangle=N\int_{E}|\langle u(p),v\rangle|^2\frac{dp}{2\pi},
\] where \(E\) is the occupied or empty semicircle respectively. Both
matrices are strictly positive since a nonzero trigonometric polynomial
cannot vanish on an arc. We claim \[
 \|T^{-1/4}u(p)\|\le K
 \quad\text{if }\operatorname{dist}(p,\{\pi/2,-\pi/2\})\le1/N. \tag{F3}
\]

Let \(v\) be any unit vector in the spectral subspace of \(T\) for
\((0,\lambda]\), \(0<\lambda\le1\). At the relevant endpoint \(p_*\)
orient the sign \(d=\pm1\) into \(E\). The function
\(g(t)=\langle u(p_*+dt/N),v\rangle\) obeys \[
 \|g\|_{L^2[0,1]}\le(2\pi\lambda)^{1/2},
 \qquad \sup_{t\in\mathbb R}|g^{(m)}(t)|\le1\quad(m\ge0).
\] The derivative bound follows by Cauchy--Schwarz since \(r/N\le1\). To
extend across the endpoint, a polynomial \(h\) of degree at most \(m\)
satisfies \[
 \sup_{[-1,1]}|h|\le A^{m+1}\|h\|_{L^2[0,1]}
\] for an absolute \(A>1\). Expand in \(\sqrt{2j+1}P_j(2t-1)\) with
\(P_j\) Legendre polynomials. On \(|2t-1|\le3\) their unnormalized
magnitudes are at most \(7^j\) by the three-term recurrence, giving the
assertion by Cauchy--Schwarz. Apply this to the Taylor polynomial at
zero with uniform remainder \(1/(m+1)!\). Choose the least \(n=m+1\ge1\)
with \(1/n!\le\sqrt\lambda\). Then \[
 \sup_{[-1,1]}|g|\le K A^n\sqrt\lambda\le K'\lambda^{1/3},
\] since \(A^n\lambda^{1/6}\le A^n/((n-1)!)^{1/3}\) for \(n>1\),
uniformly bounded. Taking the supremum over \(v\) bounds the
\textbf{norm of the whole spectral projection} of \(u(p)\) by
\(K'\lambda^{1/3}\). On shells \((2^{-j-1},2^{-j}]\) the squared norm in
(F3) is therefore bounded in sum by
\(K\sum_{j\ge0}2^{(j+1)/2}2^{-2j/3}<\infty\).

Let \(U(k)\) map a two-spinor to its interval wave \(L^{-1/2}e^{ijk}\)
times that spinor. For \(p=k/2\) with \(k=\pi+q\), the two vectors
\(u(p),u(p+\pi)\) are \(U(k)\) applied to \((1,\pm e^{ip})/\sqrt2\). On
\(B\) both lie within the range of (F3) in momentum. Hence
\(\|T^{-1/4}U(k)\|_{\rm op}\le K\) for both choices of \(T\). For
\(\Delta=D_s-C_0\) this proves \[
 \begin{aligned}
 \|T^{-1/4}\Delta T^{-1/4}\|_2
 &\le L\int_B \|T^{-1/4}U(k)\|_{\rm op}^2
 \|P_s-P_0\|_2\frac{dk}{2\pi}\\
 &\le Kx(1+\log(1/x)).
 \end{aligned} \tag{F4}
\] The factor \(L\) comes from normalized interval waves. This step
integrates amplitudes before squaring.

\subsection{Passing to square roots
uniformly}\label{passing-to-square-roots-uniformly}

Use \(T_t=T+tH\) with \((T,H)=(C_0,\Delta)\) or \((I-C_0,-\Delta)\).
Since \(T_1\ge0\), \(T_t\ge(1-t)T>0\) for \(t<1\). In an instantaneous
eigenbasis with eigenvalues \(r_i\), differentiation of the square gives
\[
 (\partial_t\sqrt{T_t})_{ij}=\frac{H_{ij}}{\sqrt{r_i}+\sqrt{r_j}},
 \qquad
 \|\partial_t\sqrt{T_t}\|_2
 \le \tfrac12\|T_t^{-1/4}H T_t^{-1/4}\|_2
 \le \frac{\|T^{-1/4}H T^{-1/4}\|_2}{2\sqrt{1-t}}.
\] Indeed \(T_t^{-1/2}\le(1-t)^{-1/2}T^{-1/2}\) by inversion and
square-root monotonicity. Sandwiching by \(T^{1/4}\) bounds
\(\|T_t^{-1/4}T^{1/4}\|_{\rm op}^2\) by \((1-t)^{-1/2}\), which proves
the last estimate without commutation. The factor \(1/(2\sqrt{1-t})\) integrates to
one and continuity covers \(t=1\). By (F4),
\(\|W_{D_s}-W_{C_0}\|_2\le K a(x)\) for \(x<e^{-1}\). Joining both signs
through \(C_0\) by (F2) and then using (F1) proves \(1-F\le C a(x)^2\). No
lower cutoff on the interval eigenvalues was imposed.

\subsection{Operational bounds}\label{operational-bounds}

The even occupation projection from Section~\ref{occupation-of-a-normalized-interval-mode}
has Bernoulli means \(p_s\) that differ by \(\delta=D_{\rm mode}=a(x)+O(x)\).
For sufficiently small \(x\), \(\delta\ge c a(x)\) for an absolute \(c>0\).
Measurement increases
root fidelity, and for the two classical distributions \(P,Q\)
Cauchy--Schwarz on the sum and difference of their square roots gives
\(\delta^2\le 1-(\sum_i\sqrt{P_iQ_i})^2\). Thus \(1-F\ge\delta^2/2\).
Thresholding the empirical occupation at the midpoint gives each error
at most \(\exp(-n\delta^2/2)\) by Hoeffding's inequality.

Conversely the optimal equal-prior error is \((1-D_n)/2\), with \(D_n\)
the half trace norm of the difference of the tensor powers. The states
commute with parity, so the Helstrom test is even. Tensoring
purifications and contracting trace distance gives \[
 D_n\le\sqrt{1-F^{2n}}\le\sqrt{2n(1-F)}\le\sqrt{2Cn}\,a(x).
\] Either error criterion at level \(\eta\) requires
\(n\ge(1-2\eta)^2/(2Ca(x)^2)\). In particular \(na(x)^2\to0\) forces
chance-level optimal mean error, and \(na(x)^2\to\infty\) suffices for
vanishing error. Bounded \(na(x)^2\) keeps the error bounded away from zero
by the first inequality since \(F\ge1-Ca(x)^2\). Near-pure interval modes
cannot improve the order.

\section{Relation to prior work and scope}

Sirker et al.~\cite{sirker} study whole-chain fidelity susceptibility in
the SSH model and separately analyze block entanglement.
Liu et al.~\cite{liu} use reduced-state fidelity to compare degenerate
ground states and locate edge modes, while Hauru and Vidal~\cite{hauru}
develop tensor-network methods for computing subsystem fidelity.
In our setting the two states are ground states of different,
equal-dispersion Hamiltonians. The measurement region is a bulk interval
with shared sublattice labeling. The critical-wave bound (F3) controls
the near-pure interval modes and makes the root-fidelity estimate
uniform in the interval length.

The logarithm is generated by
\(\varepsilon\lesssim|q|\lesssim1/L\) in the normalized interval mode.
Subsystem distances between conformal-field-theory states~\cite{zhang}
concern a different setting. The results here apply to calibrated,
free, zero-temperature lattice ground states. The optimal prefactors
and the costs of circuit depth and measurement time remain open.

\paragraph*{Funding.} None.
\paragraph*{Data availability.} No datasets were generated or analyzed in this analytical study.
\paragraph*{AI disclosure.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.
\paragraph*{Conflicts of Interest.} The author declares no conflicts of interest.

\end{document}